\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{lmodern,amsmath,amsthm,graphicx,booktabs,fancyhdr,xcolor}
\definecolor{ink}{HTML}{153B55}\definecolor{sea}{HTML}{11675F}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\sect}[2]{\par\noindent{\Large\bfseries\color{ink}#1\quad #2}\par\medskip}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{sea}\bfseries #1.}\enspace}
\newcommand{\adj}{\operatorname{adj}}

\allowdisplaybreaks
\begin{document}
\noindent{\color{sea}\sffamily\bfseries QSPACE-UNIVERSAL-P2 \quad / \quad VERSION 1}\par\medskip
\noindent{\LARGE\bfseries\color{ink} When three states cease to suffice\\[4pt]
in noise-adaptive minimax recovery}\par\medskip
\noindent{\large Atsuo Sadahiro}\par\bigskip
\noindent\textbf{Abstract.}
How rapidly can a fourth state become necessary to certify a minimax error? We study a scalar observation of the three-dimensional unit ball. A single estimator competes with the optimal estimator at each noise radius. Near a specified crossing of two analytic boundaries, the gap between the minimax ratio and the best three-state certificate is comparable to the square of the positive boundary excess. For polynomial paths of degree at most $n$, we construct switches of order $4n-2$ for every $n\ge2$. At degree ten we prove that the maximum is 38, conditional on the local enclosures and matrix certificates in Section 7. Higher order would force ten polynomial equations to have a common solution. A nonsingular divided-difference minor of size 5,448 rules out that solution. We verify the leading degree and all 392 finite evaluations from the same polynomial coefficients.
\bigskip
\sect{1}{The observation problem}
A state $x=(u,w,v)$ lies in the closed Euclidean unit ball. We observe $y=u+\eta$ and estimate
\[
 T(x)=(u,\alpha u+\beta w,rv),\qquad |\eta|\le d,\qquad d\in[0.01,1.25].
\]
Write $m(d)$ for the minimum worst-case Euclidean error with known $d$. For an estimator $A$ independent of $d$, minimize the worst-case error relative to this benchmark,
\[
 g=\inf_A\ \sup_{d,x,|\eta|\le d}
 \frac{\|A(u+\eta)-T(x)\|_2}{m(d)} .
\]
For fixed $y$, take finitely many pairs $(x_j,d_j)$ satisfying the stated bounds and $|y-u_j|\le d_j$ and minimize $\max_j\|z-T(x_j)\|_2/m(d_j)$ over $z$. Let $G_3$ be the supremum over $y$ and lists of length at most three. Let $N$ be the minimum list size witnessing $g$ at a common observation.

\lead{Path class}
Use the crossing of [L], with $\alpha_0=0.14581216$, $r_0\simeq0.151508063496533$ and $\beta_0\simeq0.147634625833098$. These decimals locate the point. Appendix B fixes it by the contact equations and the certified box in [L]. Set $\alpha=\alpha_0+\tau$ and take real polynomials $r,\beta$ in $\tau$ through the point, each of degree at most $n$. A switch has $N=4$ on one punctured side and $N=3$ on the other. Its order $\nu$ is defined by $g-G_3\asymp|\tau|^\nu$ on the four-state side.

\begin{theorem}[Switching orders]
At this crossing, subject to the enclosures and certificates in Section 7,
\[
 \nu_{\max}(n)\ge 4n-2\quad(n\ge2),\qquad \boxed{\nu_{\max}(10)=38}.
\]
Here the maximum is understood as a supremum until attainment is proved.
\end{theorem}
\newpage
\sect{1A}{Why the gap is quadratic}
The hidden coordinates of the two states are $\pm\sqrt S$, so their squared separation is $4S$. At $S=0$ they coincide. Write $\theta=(\alpha,r,\beta)$ and suppress it when fixed. Appendices A--E derive a reduced function $p$ satisfying
\[
 g^2=\max_{0\le S\le s_0}p(S),\qquad G_3^2=p(0),
\]
where $s_0>0$ is fixed locally. The function is continuously differentiable and assembled from two analytic pieces. On either piece, after shrinking the neighborhood, the following strict inequalities hold:
\[
 7\cdot10^{-6}<-p_{SS}<6.1\cdot10^{-4},\qquad
 0.44<-p_{S\beta}<0.73,\qquad 2.36<g+G_3<2.38.
\]
For the middle bound we only need $S=0$. At a join these bounds are read on each analytic extension. The strict margins at the crossing imply a common neighborhood by continuity.

\lead{A uniform estimate}
Let $\mu=p_S(0)$ and let $\varphi(\alpha,r)$ be the unique nearby zero of $\mu$ as a function of $\beta$. At the crossing $\mu=0$. The two one-sided slopes are strictly negative, so continuity, monotonicity and a sign bracket give existence and uniqueness nearby. Set $\delta=\varphi-\beta$. For $\delta>0$, integration gives $0.44\delta\le\mu\le0.73\delta$. Write $c_-=7\cdot10^{-6}$ and $c_+=6.1\cdot10^{-4}$. Integrating again, now in $S$, gives
\[
 \mu S-\tfrac12 c_+S^2\le p(S)-p(0)\le
 \mu S-\tfrac12 c_-S^2.
\]
These integrations remain valid across the join since the first derivatives agree there. A line segment contained in the join can use either extension. For $\mu\le0$ the constrained maximum occurs at zero. For $\mu>0$, use $S=\mu/c_+$ in the lower estimate and maximize the upper quadratic. The test point lies in the interval for sufficiently small $\delta$. Thus
\[
 \frac{\mu^2}{2c_+}\le g^2-G_3^2\le\frac{\mu^2}{2c_-},
 \qquad
 \boxed{66\delta^2<g-G_3<16200\delta^2\quad(\delta>0).}
\]
The constants allow both pieces to occur during optimization. The estimate gives a common order without assuming a common limiting coefficient. It is local and supplies no numerical radius.

\lead{Switching criterion}
The maximizing group configuration has four affinely independent outputs with positive weights for $S>0$, and three noncollinear outputs at zero. Appendix E checks minimality. Consequently $N=4$ precisely for $\delta>0$ and $N=3$ otherwise. The two analytic continuations of $\mu=0$ give the upper envelope used below.
\newpage
\sect{1B}{Position relative to previous work}
\lead{Quantifiers in recovery}
Foucart and Liao [1] establish linear optimal recovery for intersections of two centered hyperellipsoids, including a Hilbert-space inaccurate-data setting. At a fixed noise radius the present ball and scalar error constraint fit the deterministic framework. Appendix A gives an explicit specialization. In our ratio problem one estimator must serve the entire interval of radii and the benchmark in the denominator changes with the radius. The question is how many feasible pairs at one observation witness the worst ratio, and how the gap to a smaller witness grows.

\lead{Weighted centers}
For a fixed list, the problem of choosing its center is precisely a weighted Euclidean one-center problem [2] with weights $1/m(d_j)$. At the optimal center, eliminating affine dependencies among active outputs leaves at most four positive weights in three dimensions. The issue for a switch is whether three suffice after optimizing over observations and lists. The proof localizes those maximizers and follows the splitting of one contact into two.

\lead{Contact and interpolation}
Floater [3] obtains order $2n$ in a geometric Hermite approximation problem for conics of odd polynomial degree. Jakli\v{c} and coauthors [4] study interpolation of planar data by degree-$n$ parametric curves. Our order is a vanishing exponent at one crossing with fixed first coordinate $\alpha_0+\tau$. The target is an analytic graph in two variables, and sign change requires an odd leading order. The gap then squares this contact order. Thus $2n$ in geometric approximation cannot be compared directly with $4n-2$ here.

\lead{Matrix evidence}
The divided differences of Section 4 are coordinate selections from a tangential Loewner matrix. This terminology and the connection to realization are classical [5,6]. Polynomial completion itself has established algorithms [7]. We give a direct conversion from a nonsingular minor of size $\deg\det A$ to a completion, and use that conversion to rule out higher contact. The numerical degree estimate concerns the specific weight pattern. We make no priority claim for the general completion problem.

\lead{Relation to the companion paper}
The abstract construction in [8] gives a lower bound at a transverse analytic crossing. Here the coordinates in that construction are $t=\tau$, $y=r-r_0-R_1\tau$ and $z=\beta-\beta_0-B_1\tau$. Subtracting the tangent preserves the degree bound. Section 2 recalls the construction so that the nonvanishing conditions can be checked against this model. A generic upper bound for translated graphs does not settle the case of the fixed graphs. Sections 3--6 address precisely that case.
\newpage
\sect{2}{A construction on either boundary}
\lead{Local reduction [L]}
Near the crossing the boundary is $\max_i\varphi_i(\alpha,r)$ for two real analytic graphs. Put $\delta_i=\varphi_i-\beta$ and $\delta=\max_i\delta_i$. We use
\[
 N=4\ \Longleftrightarrow\ \delta>0,\qquad N=3\text{ otherwise},\qquad
 g-G_3\asymp\delta^2\quad(\delta>0).
\]
The constants are uniform locally. The two graphs meet along an analytic curve
$r_s=r_0+R_1\tau+O(\tau^2)$, $\beta_s=\beta_0+B_1\tau+O(\tau^2)$.
Graph I is active for $r>r_s$ and II for $r<r_s$. Their $r$-slopes are distinct. On either graph define
\[
 f(\tau,y)=\varphi_i(\alpha_0+\tau,r_0+R_1\tau+y)
 =\beta_0+B_1\tau+by+C\tau^2+T\tau y+ay^2+O((|\tau|+|y|)^3).
\]
Here $T$ denotes a mixed coefficient. We need $aT\ne0$ [J]. The respective pairs $(T,a)$ are approximately $(0.032975,-0.024570)$ and $(0.195335,-0.073980)$.

\lead{Scaling}
Set $\sigma=1$ on I and $-1$ on II. Take $\varepsilon>0$, $\tau=\varepsilon s$ and
\[
 X(s)=\sigma s^2+\sum_{j=3}^n x_js^j,\qquad
 r(\tau)=r_0+R_1\tau+\varepsilon X(\tau/\varepsilon).
\]
Take $\beta$ to be the degree-$n$ Taylor truncation of $f(\tau,\varepsilon X(\tau/\varepsilon))$.
The quadratic coefficient $\sigma/\varepsilon$ selects the same graph on both sides for small fixed $\varepsilon$. The analytic continuation to $\varepsilon=0$ of
\[
 \frac{f(\varepsilon s,\varepsilon X)-\beta_0-\varepsilon(B_1s+bX)}{\varepsilon^2}
\]
has value $(C-ac^2)s^2+aY^2$, where $c=T/(2a)$ and $Y=cs+X$.

\lead{Reverse the coefficients}
Write $W(z)=z^nY(1/z)$ and $u_j=\binom{1/2}{j}$. Choose
\[
 \lambda=\frac{cu_{n-2}}{\sigma u_{n-1}},\qquad D=\frac{\sigma}{u_{n-2}\lambda^{n-2}},
 \qquad W=D\sum_{j=0}^{n-1}u_j(\lambda z)^j .
\]
The last two coefficients are $\sigma,c$. Since $W^2=D^2(1+\lambda z)+O(z^n)$, orders $n+1$ through $2n-2$ vanish in the scaled limit while order $2n-1$ has coefficient $aD^2\lambda\ne0$.

\lead{Lift to positive scale}
Multiplication by $2W$ modulo $z^n$ is invertible. The kernel after retaining only degrees $2,\ldots,n-1$ therefore has dimension two. Variations of $D,\lambda$ span it by the first two coefficients. The determinant on the last two coefficients is $D u_{n-2}u_{n-1}\lambda^{2n-4}\ne0$. Fixing those coefficients makes the restricted derivative invertible. The implicit function theorem supplies analytic $x_j(\varepsilon)$ preserving the cancellations. For $n=2$ there are no equations. The first omitted nonzero term has odd degree $2n-1$, giving the switch and order $4n-2$.
\newpage
\sect{3}{The obstruction at degree ten}
\lead{Parity and tangent}
Orient the parameter temporarily so the four-state side is positive. One analytic $\delta_i$ realizes the maximum on a small positive interval, since the difference of the two germs has a fixed sign or vanishes identically. On the negative side $\delta_i\le0$. Its order is odd, so $\nu$ is twice an odd integer. If $\nu>38$, this order is at least 21. Both linear coefficients are nonnegative by the negative side, while their maximum is zero by the positive side. Both vanish. The distinct slopes force the common tangent $(R_1,B_1)$. Return now to $\alpha=\alpha_0+\tau$.

\lead{Ten equations}
Write $f(\tau,z\tau^2)=\sum f_{k,j}\tau^kz^j$ on the selected graph and let $X_j$ denote the coefficient of $\tau^j$ in $r$ for $2\le j\le10$. With an auxiliary variable $X_1$, set
\[
 H_k=\sum_{\sum j p_j=k}\frac{m!}{\prod_{j=2}^{10}p_j!}\,
 f_{p_1+2m,m}X^p,\qquad m=\sum_{j=2}^{10}p_j .
\]
Substitution gives $H_{11}=\cdots=H_{20}=0$ at $X_1=1$ because $\beta$ has degree at most ten. This is a necessary condition.

\lead{Weighted elimination [E]}
Give $X_j$ weight $j$. Keep $x=X_1,y=X_2$ as parameters. Use as columns the monomials in $X_3,\ldots,X_{10}$ of weight at most 52. Use as rows all monomial multiples in these variables of the ten equations up to that weight. At weight $d$, the counts for $j$-fold relations are
\[
 [z^d w^j]\ \prod_{h=3}^{10}(1-z^h)^{-1}\prod_{k=11}^{20}(1+wz^k).
\]
The alternating maps delete one chosen equation and multiply by it. Successive maps compose to zero by commutativity. The ranks in Section 3B explain the row selection. For exclusion it suffices that each retained row is a multiple of one of the ten equations and that the chosen pivot block is invertible. We use only this forward implication.

\begin{center}
\begin{tabular}{lrr}\toprule
Stage & Rows & Columns\\\midrule
All multiples &28,562&16,985\\
After relations &17,041&16,985\\
After 16,498 pivots &543&487\\\bottomrule
\end{tabular}
\end{center}
Call the reduced matrix $S(x,y)$. The monomial evaluation vector still contains the constant 1 on a free column. A common solution therefore gives a nonzero right kernel. In $M(t)=S(1/8,t)$ each entry has weight equal to its row weight minus its column weight before specialization. Indeed $M_{ij}(X_2/64)=8^{-a_i}S_{ij}(1,X_2)8^{b_j}$ for row and column weights $a_i,b_j$. The two diagonal scalings preserve rank.
\newpage
\sect{3A}{From contact equations to matrix entries}
\lead{Lifting the crossing}
We use the ten equations in Appendix B for the seam. For a graph, drop $x-y=\xi$, prescribe $r$ and use the nine remaining equations with either analytic continuation of the $X$ benchmark. At the join the values and first derivatives of the benchmarks agree. Thus the same root starts both continuations. Write $u$ for the unknown vector and $D$ for the corresponding Jacobian with respect to $u$ at the root.

For a prescribed parameter series, let $u_{<k}$ be the solution through degree $k-1$. At degree $k\ge1$ substitution into the residual $\mathcal F$ gives
\[
 D u_k=-[\tau^k]\mathcal F(u_{<k},\text{parameters}(\tau)).
\]
Indeed, a new term $u_k\tau^k$ contributes through the constant Jacobian only. The interval inverse tests give invertibility and hence analytic germs by the implicit function theorem. The seam lift supplies $R_1$. On each graph we prescribe $r=r_0+R_1\tau+z\tau^2$ and recover $\beta$ from $\rho$.

\lead{Interpolation and scaling}
A power $z^j$ costs at least $2j$ powers of $\tau$. At order $k$ we therefore need only $1+\lfloor k/2\rfloor$ distinct samples. The replay uses integers starting at $-4$, checking unused samples for consistency. There are 121 coefficients per graph through order 20. With $X_1=x/8$ the coefficient attached to $p$ in Section 3 is
\[
 c_p=8^{-p_1}\frac{m!}{\prod_{j=2}^{10}p_j!}f_{p_1+2m,m}.
\]
For each interval $[l,h]$ obtained for $c_p$, the integer $v$ used in the stored matrix satisfies $v-1\le 2^{768}l\le2^{768}h\le v+1$. This tests the full interval, beyond checking overlap of two computations.

\lead{Sparse reconstruction}
For a retained multiple $X_3^{q_3}\cdots X_{10}^{q_{10}}H_k$, the column is indexed by $(q_j+p_j)_{j=3}^{10}$. The exponents on $x,y$ are $p_1,p_2$. Rebuilding this list row by row checks all 2,729,102 terms on graph I and 2,743,768 on graph II, including repeated placements of the same integer. We check the pivot indices, the free columns and the row order against the weights used in Section 5.
\newpage
\sect{3B}{Why the constant pivots suffice}
\lead{Ranks at one weight}
Let $E_j$ be the space counted in Section 3 for fixed weight $d$ and subset size $j$. Write $(a,b,c,e,g_4)$ for their dimensions in order. There is no $E_5$ contribution since $11+12+13+14+15>52$. In row notation the alternating maps form a complex
\[
 E_4\longrightarrow E_3\longrightarrow E_2\longrightarrow E_1\longrightarrow E_0.
\]
At $x=y=0$ we certify square minors of the successive sizes
\[
 g_4,\quad e-g_4,\quad c-e+g_4,\quad \min(a,b-c+e-g_4).
\]
At each step the pivot columns of the preceding map are omitted from the available rows. The product-zero identity expresses those rows in terms of the others. This proves the upper bounds for these maps. The minors give the matching lower bounds.

\lead{Restoring the parameters}
Order the monomials by weight. A nonconstant term in the parameters lowers the remaining monomial weight strictly. The relations from pairs of equations are still exact after restoration. Their selected constant coefficients eliminate the same redundant rows, with possible corrections in lower weights. Induction over weights gives the retained matrix. Its selected square pivot block is block lower triangular with invertible constant diagonal blocks. Its inverse is polynomial by forward substitution. In particular, any solution of the retained equations restricts to a kernel vector of the reduced matrix. The constant monomial is free, so this vector cannot vanish.

\lead{Integer residual test}
For the constant maps the coefficients have $p_1=p_2=0$. The replay also tests the $p_1=0$ coefficients with $p_2$ unrestricted against the archived $2^{-120}$ grid. For a scaled square block $A$, let $C/2^s$ be its truncated center and $W/2^t$ an inverse candidate. The entry error is at most $2/2^s$ by the input enclosure and the checked scale shifts. With at most $k$ entries per row, $U\ge\|W\|_\infty$ and $2^{48}L\ge\|2^{s+t}I-CW\|_\infty$, we have
\[
 \|I-AW/2^t\|_\infty\le(2^{48}L+2kU)/2^{s+t}<1.
\]
The last comparison is checked for all 92 nonempty minors on each graph. Floating point inversion proposes $W$ only. The test uses integer products.
\newpage
\sect{3C}{Propagating errors through elimination}
\lead{Two computations}
Write $M(x,y)=S(x/8,y)$ here, so the univariate matrix of Section 3 is $M(1,t)$. A row of weight $d$ and free column of weight $h$ give a polynomial
\[
 \sum_{j=0}^{\lfloor(d-h)/2\rfloor}c_j x^{d-h-2j}y^j.
\]
We bound all coefficients using the recomputed magnitude and residual bounds of Section 7H. Separately we recompute $M(0,1)$ from the sparse input, dropping terms with positive $x$ exponent before solving. Thus the second test does not use the archived polynomial residuals.

\lead{One weight at a time}
Use $Q=2^{640}$ for the polynomial computation and $Q=2^{768}$ at $(0,1)$. Each true input coefficient differs from its integer center $v$ divided by $Q$ by at most $1/Q$. For the first computation this follows by flooring the original integer after division by $2^{128}$. Initialize the free columns with the identity. Let $X_j$ denote an integer solution center, $w_j$ an upper bound for the absolute values of its coefficients, and $e_j/Q$ a bound for the error per coefficient. Free columns have $e_j=0$.

Let $J$ index the current pivot variables and $D$ be their true constant block. Suppose $R$ bounds the absolute integer residual of each coefficient in the current pivot equations, evaluated with centers at scale $Q^2$. A right-hand side bound in units of $1/Q$ for the error equation is
\[
 r_i=\left\lceil R/Q\right\rceil+
 \left\lceil Q^{-1}\sum_{(j,v)\text{ in row }i}
 \big(w_j+\mathbf 1_{j\notin J}(|v|+1)e_j\big)\right\rceil.
\]
Each monomial shifts one coefficient to one destination. The term $w_j$ pays for input uncertainty. Errors on $J$ already occur on the left in $D$. This explains why the second term includes only previously determined variables.

\lead{Left residual}
For an inverse candidate $B$ with $\epsilon\ge\|I-BD\|_\infty$ and $\epsilon<1$, compute $z\ge |B|r$ componentwise. From $D^{-1}=(I-(I-BD))^{-1}B$ we can take
\[
 e_j=\left\lceil z_j+\frac{\epsilon}{1-\epsilon}\max_i z_i\right\rceil .
\]
For an output row take $J$ empty and replace the residual term by one unit for final truncation. The same induction works for both computations.
\newpage
\sect{3D}{The leading determinant}
\lead{Why this particular point matters}
Let $A_*$ be the first 487 rows of $M(0,1)$ in the chosen row order. In the determinant expansion every term has weighted degree $22675-11779=10896$. A power $t^{5448}$ in $\det A(t)$ can arise only when every factor uses $x$ exponent zero. Thus
\[
 [t^{5448}]\det A(t)=\det A_* .
\]
Nonvanishing of this coefficient proves the exact degree. It does not identify the value of $G$ at infinity. The latter boundedness follows separately by row replacement in Section 5.

\lead{A direct test at the leading point}
For both graphs we performed the 42 successive solves at $(0,1)$. Floating point updates propose integer corrections. Applying each correction to the integer residual as well as the solution gives an exact residual for the final center. Section 3C encloses the true leading matrix. Let $A_0$ denote its center, with entry errors at most $2^h$. For an arbitrary numerical inverse candidate $V$, a sufficient test is
\[
 \rho=\|I-A_0V\|_\infty+487\cdot2^h\|V\|_\infty<1.
\]
This certifies the selected rows directly. The auxiliary homogeneous rank tests at weights 49 through 52 are unnecessary for this implication.

\begin{center}
\begin{tabular}{lrrr}\toprule
Graph & Maximum $\epsilon$ (upper bound) & $h$ & Bound on $\rho$\\\midrule
I & $1.324\cdot10^{-5}$ & $-551$ & $2^{-500}$\\
II & $8.651\cdot10^{-6}$ & $-550$ & $2^{-500}$\\\bottomrule
\end{tabular}
\end{center}

\lead{A smaller integer witness}
At $x=0$, opposite weight parities give zero entries. Ordering by parity splits the test into sizes 252 and 235. For a portable check we floor the center and inverse candidate to 224 fractional bits. Use the rounded candidate directly and increase the entry radius by $2^{-224}$ for the rounded center. Exact integer products on the two blocks give $\rho<2^{-100}$ on both graphs. This second comparison reuses the propagated entry bounds.

\lead{Full polynomial bounds}
The 543 rows and 487 columns contain 3,225,029 coefficient positions per graph. Using the regenerated stage bounds, the largest error before conversion to 256 fractional bits is bounded by $2^{-249}$ on I and $2^{-256}$ on II. Include another $2^{-256}$ for conversion, as in Section 7.
\newpage
\sect{4}{From a divided difference to a left inverse}
\begin{lemma}[Polynomial completion]
Let $M=[A^{\mathsf T},C^{\mathsf T}]^{\mathsf T}$ be a real polynomial matrix, with $A$ square and $C$ having $r$ rows. Suppose $p=\det A$ is nonzero of degree $d>0$, and $G=CA^{-1}E$ is bounded at infinity for a constant matrix $E$. Take disjoint sets of real points $a,b$ with $p(a)p(b)\ne0$. If the block matrix
\[
 \left[\frac{G(a)-G(b)}{a-b}\right]_{a,b}
\]
has a nonsingular $d$-row, $d$-column minor $B$, then $M$ can be completed by $r$ polynomial columns to a matrix with nonzero constant determinant.
\end{lemma}
\begin{proof}
Stack the coordinate rows of the selected left indices $(a,i)$ in a matrix $P$ and put $T=B^{-1}P$. For each selected right index $(b,j)$ form the column
\[
 D_{:,(b,j)}(t)=\frac{M(t)-M(b)}{t-b}A(b)^{-1}Ee_j.
\]
These columns are polynomial. Split $D$ into $D_1,D_2$ at the same row boundary as $M$. The corresponding column of $F=D_2-CA^{-1}D_1$ is $(G(t)-G(b))e_j/(t-b)$. With $J$ consisting of a zero block above $I_r$, block elimination gives
\[
 R=[M,\ J-DT],\qquad \det R=p\det(I_r-FT).
\]
As $F=O(1/t)$, the polynomial on the left has degree $d$ and the leading coefficient of $p$. At each $a$ the selected rows of $F(a)$ are the corresponding rows of $B$. Hence $k_a$ rows of $I_r-F(a)T$ vanish, where $k_a$ counts the selections at $a$. Since $\sum k_a=d$,
\[
 \det R=\operatorname{lc}(p)\prod_a(t-a)^{k_a}.
\]
At a remaining root $a$ choose a nonzero vector $v$ in the right kernel of the current $R(a)$. Some appended coordinate $v_j$ is nonzero because $A(a)$ is invertible. Normalize $v_j=1$ and replace column $j$ by $R(t)v/(t-a)$. Its entries are polynomial, and multilinearity divides the determinant by $t-a$. The original columns stay fixed. Repeating $d$ times gives the completion. The first rows of its polynomial inverse give a left inverse of $M$.
\end{proof}

\lead{Example with a repeated selection}
Let $A=\operatorname{diag}(t^2+1,t+3)$, $C=\operatorname{diag}(t+1,1)$, $E=I_2$. Select both components at 0 and the first at 1 on the left, and both at 2 and the first at 3 on the right. Then $\det B=1/750$. The successive determinants are $t^2(t-1),t(t-1),t-1,1$. The example uses only three of four available rows and columns.
\newpage
\sect{5}{A smaller degree bound}
\begin{corollary}[Remainder reduction]
Suppose a polynomial left inverse exists in the setting of Section 4. Let $a_i,c_k,b_j$ denote the row weights of $A$, row weights of $C$, and column weights of $M$, respectively. Assume each entry has degree at most half the corresponding weight difference, rounded down, and $2d=\sum_i a_i-\sum_j b_j$. There is a polynomial left inverse $[U,V]$ satisfying
\begin{align*}
 \deg V_{jk}&\le d-1,\\
 \deg U_{ji}&\le\max\left\{\left\lfloor(b_j-a_i)/2\right\rfloor,
 d-1+\max_k\left\lfloor(c_k-a_i)/2\right\rfloor\right\}.
\end{align*}
\end{corollary}
\begin{proof}
Start with $U_0A+V_0C=I$. Divide entrywise to write $V_0=pZ+V$, with $\deg V_{jk}<d$. Set
\[
 U=U_0+ZC\adj(A).
\]
This is polynomial and $UA+VC=I$ since $\adj(A)A=pI$. Over the rational function field, $U=A^{-1}-VCA^{-1}$. A cofactor obtained by deleting row $i$ and column $j$ has degree at most $\lfloor(2d-a_i+b_j)/2\rfloor$. For $(CA^{-1})_{ki}$, replacing row $i$ by row $k$ of $C$ yields a numerator of degree at most $\lfloor(2d-a_i+c_k)/2\rfloor$. Subtracting $d$ gives the growth exponents at infinity. Taking the maximum in the expression for $U$ proves the claim because $U$ is polynomial.
\end{proof}

\lead{Specialization [E]}
After ordering the rows of $M$, take the first 487 as $A$, the last 56 as $C$, and take the last 56 columns of $I_{487}$ as $E$. Both graphs have the same counts.
\begin{center}
\begin{tabular}{lrrr}\toprule
Weight & $\le50$ & 51 & 52\\\midrule
$A$ &431&32&24\\
$C$ &0&24&32\\\bottomrule
\end{tabular}
\end{center}
Section 3D certifies the selected leading matrix at $(x,y)=(0,1)$. The weight sums give $2d=22675-11779=10896$. In $G$, a row of weight at least 51 is replaced by one of weight at most 52. Thus $G$ is bounded at infinity. Since $\min a_i=38$, $\max b_j=37$, and $\max c_k=52$, the degree bounds are
\[
 \boxed{\deg V\le5447,\qquad \deg U\le5447+7=5454.}
\]
The earlier bound 6,835 from completion cofactors [V] is sufficient for existence. The reduced bound does not assert minimality.
\lead{Why the additive term can matter}
In a separate two-column example take $A=\operatorname{diag}(1,t^8)$ and $C=(t^7,1-t)$, with weights $a=(2,16)$, $b=(2,0)$, $c=16$. The second row of any left inverse must satisfy $v(1-t)=1\bmod t^8$. Hence $v=1+t+\cdots+t^7\bmod t^8$ and its first entry in $U$ is $-t^7v$, of degree at least 14. Equality holds with this shortest representative and second entry 1. Here $14=(8-1)+7$. This example concerns the general degree estimate only.
\newpage
\sect{6}{Certifying the full minor}
The tables [D,V] specify 98 points on each side for each graph. Use 56 components at each of the first 97 points and 16 at the last. This gives $97\cdot56+16=5448=d$. The row and column selections can differ. Throughout, unselected positions are padded by zeros, with the identity restricted to selected positions.

\lead{Structured residual}
Write $B_0$ for the center of the minor, and $g_a,g_b$ for the stored centers of $G$. Before restriction write $U_i=[g_{a_i},I]$, $V_j=[I,-g_{b_j}^{\mathsf T}]^{\mathsf T}$. These are local symbols. With the provided factors $Z_j,W_h$, define
\[
 X_{jh}=\frac{Z_jW_h}{a_h-b_j},\qquad
 K(t)=I-\sum_j\frac{V_j Z_j}{t-b_j}.
\]
Partial fractions give $(B_0X)_{ih}=U_i(K(a_i)-K(a_h))W_h/(a_i-a_h)$ for $i\ne h$, and $U_i K'(a_i)W_i$ on the diagonal. [D] bounds the rounding in both expressions. Let $C_{ih}$ bound the maximum absolute row sum of the corresponding block of $I-B_0X$.

\lead{Propagation}
Let $\epsilon_s(t)$ bound the absolute error in any entry of column $s$ of $G(t)$. For positive block weights $\lambda_h$, set $v_{js}=\sum_h\lambda_h\sum_l |(X_{jh})_{sl}|$. A triangle inequality bounds the weighted row sums of $I-BX$ by
\[
 \gamma=\max_i\frac{1}{\lambda_i}\left[
 \sum_h C_{ih}\lambda_h+
 \sum_j\frac{\sum_s(\epsilon_s(a_i)+\epsilon_s(b_j))v_{js}}{|a_i-b_j|}\right].
\]
Any upper bounds on the nonnegative terms suffice. For the baseline test, graph II uses the maximum column error times the sum of the $v_{js}$ and graph I retains column information. In the recheck [V] the common denominators clear all coordinate differences before comparison.
\begin{center}
\begin{tabular}{lrrr}\toprule
Graph & Worst left point & Bound, rounded up & Last diagonal norm\\\midrule
I & $-1/16$ &0.419976&$4.261\cdot10^{-8}$\\
II & $-128$ &0.425403&$4.269\cdot10^{-20}$\\\bottomrule
\end{tabular}
\end{center}
The last column concerns the center alone. Each of the 196 block inequalities is strictly below $43/100$. Thus the true selected $BX$ is invertible by the geometric series, and $B$ is invertible. Section 4 now gives a left inverse on each graph. This excludes the kernel required in Section 3, including at finite complex parameters. With the inputs of Section 7, this proves Theorem 1 by Section 2.
\newpage
\sect{7}{Evidence and scope}
\lead{What the certificate checks}
At each point let $A_0,C_0$ be normalized matrix centers, $D$ a candidate for $A^{-1}$ and $H$ a candidate for $CA^{-1}$. If $\|A-A_0\|\le e_A$ and $\rho=\|I-A_0D\|+e_A\|D\|<1$ in maximum row-sum norm, then $\|A^{-1}-D\|\le\|D\|\rho/(1-\rho)$. The exact identity
\[
 G-HE=\big[(C-C_0)-H(A-A_0)-(HA_0-C_0)\big]A^{-1}E
\]
propagates the error to the selected columns in normalized coordinates. For an entry with weight difference $l$ and row error exponent $e$, the radius used before propagation is
\[
 (2^e+2^{-256})\,2^{-hl}\sum_{j=0}^{\lfloor l/2\rfloor}|t|^j+27\cdot2^{-364},
\]
where $2^{-2h}|t|\le1$. Restoration multiplies entries by $2^{h(c_k-a_i)}$. The tables in [D,V] specify the extra column sums, rounding and selected masks.

\lead{Dependencies}
The tags below identify the computational stages. Theorem 1 uses the local geometry, the selected pivot blocks and the two selected minors. The abstract completion lemma and degree reduction are algebraic statements independent of those records.

\begin{description}
\item[{[L]}] S17--S19. Definition of the crossing, the two analytic graphs, uniform quadratic comparison and parity. The directional coefficient need not be constant.
\item[{[J]}] S22. Nonzero mixed and quadratic coefficients, and the analytic path construction reproduced in Section 2.
\item[{[E]}] S31--S32. Constant pivot tests, choice of rows, leading determinant and normalization. The selected leading determinant is tested directly in Section 3D.
\item[{[D]}] S33--S37. Divided differences, center and error bounds, factor products and the two final minors.
\item[{[V]}] S38. Separate integer implementation using stored intermediate data, with a direct factor calculation for the final diagonal block on both graphs.
\end{description}

\lead{Scope}
The conclusion requires the numerical inputs above. In particular a small residual for a matrix built from stored centers would be insufficient without a bound connecting those centers to the analytic graphs. The explicit degree bound in Section 5 is supplementary. For exclusion alone, the determinant formula of Section 4 suffices. Away from the left nodes $R$ is invertible, and at those nodes $A$ is invertible.

\lead{Open problem}
Whether $4n-2$ is an upper bound at this crossing for every $n\ge2$ remains open.
\newpage
\sect{7A}{What was recomputed}
\lead{Local tests}
We ran the interval scripts for the seam and the contacts in S17 and S18, including the cover with 119 cells. Appendices A--E describe how the local tests enter the argument. The rounded coordinates in the text serve only to identify the solution.

\lead{Elimination}
We regenerated the 92 local minor tests per graph and verified left inverse residuals for the 42 constant blocks on each graph. An initial propagation used four stored groups of free columns. Of 1,086 row exponents, 1,085 matched the stored bounds. The new exponent for row 479 of graph II (zero-based, before reordering) is $-272$ instead of $-271$. All later comparisons retain the original conservative bounds.

\lead{Final comparisons}
For each graph the selected rows and columns each consist of 97 groups of 56 and one group of 16. We ran the integer recheck on the stored intermediate bounds. For each left group let $c,l,r$ denote the three nonnegative contributions after clearing denominators and let $q$ be the common positive denominator. The bundled script independently checks
\[
 100(c+l+r)<43q
\]
in every row of the two tables. In the weighted block norm of Section 6 this gives $\|(BX)^{-1}\|<100/57$ by the geometric series. This bound concerns the product with the candidate inverse.

\lead{Direct multiplication}
For each graph we also formed the last diagonal block of the center residual directly from the archived factors, summing all 98 contributions. The last column of the table in Section 6 bounds its maximum absolute row sum. This direct sum tests one block. Section 7D reconstructs the full set of bounds using the structured product.

\lead{Remaining dependencies}
The new 1,792-bit ball calculation encloses the root within the S17 box. The fixed inverse iteration has defect below $10^{-420}$ and center displacement below $10^{-480}$ on a box of radius $10^{-460}$. All 242 coefficient intervals have width below $2^{-830}$. Sections 7H and 7I connect the sparse input to the polynomial centers used at all finite nodes. The factors remain inputs whose products were recomputed and tested. Their accuracy is not assumed. The leading-point calculation is separate. No external replication is claimed.
\newpage
\sect{7B}{From stored polynomials to finite nodes}
\lead{Normalization and rounding}
At a finite node let $x=2^{-h}$, $y=tx^2$, and $q=2^{-364}$. Section 3C gives the evaluation as $x^l$ times a polynomial in $t$ of degree at most 26. A shift in Horner evaluation costs less than $q$ before propagation. Its contribution at the output is bounded by $q x^l |t|^j\le q$ because $2j\le l$ and $|t|x^2\le1$. The final shift costs at most one more unit. This gives the $27q$ in Section 7 even when $|t|>1$. We retain the archived exponents validated in Section 3D.

\lead{A column bound}
In normalized coordinates write $Y=HA_0-C_0$. Let $d^A,d^C$ be the vectors of row sums of the entry radii in Section 7, and put
\[
 b=\|Y\|_\infty+\max_i\left(d^C_i+\sum_k|H_{ik}|d^A_k\right),\qquad
 \Delta=\|D\|_\infty\rho/(1-\rho).
\]
If $m$ bounds the largest absolute entry of $DE$, then each output entry has error at most $b(m+\Delta)$. The first 431 columns of $H$ can be bounded by subtracting the absolute row sum of its recorded tail from a full row bound and using the maximum of the first 431 radii. For $|t|<1$, a second bound uses the geometric sum $1/(1-|t|)$ and absolute column sums of $DE$ where available.

\lead{Graph I at $t=13/2$}
Partition the 487 columns by weight into groups $J$. Let $d^A_{iJ},d^C_{iJ}$ denote entry radii, constant across each such group within a row. Put
\[
 c_J=\max_i\left(d^C_{iJ}+\sum_k|H_{ik}|d^A_{kJ}\right).
\]
Splitting $A^{-1}E=DE+(A^{-1}-D)E$ in the identity of Section 7 gives the additional bound for column $s$
\[
 \|Y\|_\infty m+b\Delta+\sum_J c_J\sum_{j\in J}|(DE)_{js}|.
\]
Use the minimum of the applicable bounds, restore the weights and add one unit $q$ for rounding. Removing only this grouped estimate raises the maximum block bound on graph I to about 15.4974 at the left node $15/2$. This diagnoses a loss of precision in the estimate. It gives no evidence of singularity.
\newpage
\sect{7C}{A uniform test at twice the input radii}
\lead{Test statement}
For each of the 196 nodes on each graph, consider normalized matrices $A,C$ in boxes about the stored centers. Double every upward-rounded entry radius of Section 7, including the Horner allowance. Keep the centers, inverse candidates, residual records, point selection and block weights fixed. For every simultaneous choice in these enlarged boxes, the finite inverses exist and the selected divided-difference matrices remain nonsingular, conditional on the center and residual data.

\lead{Calculation}
Apply Sections 7 and 7B with the enlarged radii. Recompute $\rho$, $\Delta$, the column bounds, and both endpoint contributions of Section 6. The center contribution is unchanged. Monotone upper bounds on the absolute errors apply to all choices simultaneously. The test uses a strict rational comparison for each block. The following numbers round the resulting maxima upward.
\begin{center}
\begin{tabular}{lrrrr}\toprule
Graph & Scale & Maximum $\rho$ bound & Maximum $\gamma$ bound & Worst left $t$\\\midrule
I & 1 & $7.20\cdot10^{-31}$ & 0.419976 & $-1/16$\\
I & 2 & $7.20\cdot10^{-31}$ & 0.839951 & $9/16$\\
II & 1 & $1.22\cdot10^{-38}$ & 0.425403 & $-128$\\
II & 2 & $1.22\cdot10^{-38}$ & 0.712708 & $9/4$\\\bottomrule
\end{tabular}
\end{center}
The largest inverse test occurs at $19/32$ on I and $15/16$ on II for both scales. Although the displayed $\rho$ bounds are unchanged at this precision, the comparisons use the new numerators. Since both maxima of $\gamma$ remain below one, the same geometric series argument as in Section 6 applies. This statement concerns finite matrix entries. It does not permit arbitrary perturbations of the physical model or its leading determinant.

\lead{Recomputation from coefficient files}
The two coefficient files contain 3,225,029 integer centers each. We verified their digests, row metadata and error exponents. An initial replay covered 13 nodes on graph I and 12 on II. We then ran the evaluator at the other 183 and 184 nodes respectively. Every record matched the archive byte for byte, including its four norm summaries and $56\times56$ selected center. This covers 1,229,312 output entries. The special auxiliary table for $13/2$ also matched. Section 7F uses the additional column and row sums computed in these runs.
\newpage
\sect{7D}{Reconstructing the residual from factors}
\lead{Integer inputs}
For each graph, use 98 pairs $Z_j,W_j$ of sizes $56\times112$ and $112\times56$ with unit $q=2^{-364}$. The last block has only 16 selected coordinates on each side. We verified the stored masks and zero padding before multiplication. The coordinate lists need not coincide. The test uses the given factors as a candidate and needs no accuracy assumption on their construction.

\lead{Center contribution}
Compute $V_jZ_j$ exactly. To evaluate $K(a_i)$ and $K'(a_i)$, truncate each quotient in their defining sums toward zero in units of $q^2$. Each resulting matrix differs from its target by at most $\tau_0=112\cdot98q^2$ in maximum absolute row sum. Write
\[
 R_i=U_i\widehat K(a_i),\quad S_i=\widehat K(a_i)W_i,\quad
 u_i=\|U_i\|_\infty,\quad w_i=\|W_i\|_\infty .
\]
For $R_i^*$ obtained by flooring $R_i$ in units of $q$, the extra row error is at most $112q$. With $s_{hl}=\sum_j|(S_h)_{lj}|$ and $p_{il}=\max_j|(U_i)_{jl}|$, Section 6 gives
\begin{align*}
 C_{ii}&=\|I_i-U_i\widehat K'(a_i)W_i\|_\infty+\tau_0 u_iw_i,\\
 C_{ih}&=\frac{\|R_i^*W_h\|_\infty+112qw_h+2\tau_0u_iw_h+
 \sum_l p_{il}s_{hl}}{|a_i-a_h|}\quad(i\ne h).
\end{align*}
Here $I_i$ is the identity restricted to retained coordinates. The last sum bounds $\|U_i S_h\|_\infty$ by the triangle inequality applied one column at a time.

\lead{Endpoint contribution}
For every pair form $Z_jW_h$ exactly. For each row $s$ save
$P_{jsh}=\lceil\sum_l|(Z_jW_h)_{sl}|\rceil$ in real units. Both graphs now use these individual bounds. Each graph has 9,604 factor pairs and 537,824 row bounds. We checked their sums against the exact totals with less than 56 units of rounding slack per pair. A separate scalar integer calculation repeated one selected row of each product.

\lead{Agreement}
The reconstructed norms, diagonal residuals, unrounded block totals and cross-product bounds agreed with the archived tables. The detailed row tables also agreed on graph I. The additional row tables for II allow the same estimates on both graphs.
\newpage
\sect{7E}{Tolerance of the original comparison matrix}
\lead{A fixed nonnegative comparison matrix}
Let $s$ now denote the common factor multiplying the rounded entry radii in Section 7B. Round upward again in units of $q$, including in the geometric bound. Keep the same centers and factors. For positive distances $d$ use $L(d)=2^{-160}\lceil2^{160}/d\rceil$ in place of reciprocal distances, including in the off-diagonal $C_{ih}$. Define
\[
 T_{ih}(s)=C_{ih}+\sum_j L(|a_i-b_j|)L(|a_h-b_j|)
 \sum_m (\epsilon_m(a_i;s)+\epsilon_m(b_j;s))P_{jmh}.
\]
This bounds the block residual for all simultaneous perturbations in the prescribed boxes. With $w>0$, let $r_i=(T(s)w)_i/w_i$. Then $\max_i r_i<1$ is sufficient. We used positive iteration in floating point to propose weights, then checked each ratio with integers. The choice of weights may depend on $s$.

\lead{A converse for this test}
If $\min_i r_i>1$, no positive weights can give an upper bound below one for this $T(s)$. Indeed, for a second vector $v>0$ take $k$ minimizing $v_i/w_i$. Positivity gives
\[
 (T(s)v)_k\ge(v_k/w_k)(T(s)w)_k>v_k .
\]
All estimates defining $T(s)$ are nondecreasing while the inverse tests hold. A failed inverse test also precludes this certificate. Thus the two comparisons bracket the supremum of admissible scales for the fixed procedure.

\lead{Integer comparisons}
For each scale, the maxima below are rounded upward. The original weights on graph I give $\max r_i>1.008$ at 2.402. Changing only the weights in this test gives a strict certificate.
\begin{center}
\begin{tabular}{lrrr}\toprule
Graph & $s=1$ & $s=2$ & $s=2.402$\\\midrule
I & 0.419976 & 0.833592 & 0.999866\\
II & 0.022050 & 0.042599 & 0.050873\\\bottomrule
\end{tabular}
\end{center}
At $s=2.403$ on I, all 98 ratios exceed $1.000278$. Consequently the supremum $s_*$ for which both graphs admit positive weights for this specific $T(s)$ satisfies
\[
 \boxed{2.402\le s_*\le 2.403}.
\]

\lead{Interpretation}
This is a threshold for a sufficient test with fixed centers, factors and rounding rules. Failure of this test says nothing about singularity of the actual matrix. It gives no upper bound on the tolerance of a different certificate. In particular the scale does not change the physical path or the exponent 38.
\newpage
\sect{7F}{Retaining the output rows}
\lead{Where a common bound loses information}
Section 7B uses a single entry bound for $DE$ and, at some nodes, an absolute column sum. With all finite centers recomputed, we can use both estimates at every node, including $|t|\ge1$. We can also delay the maximum over output rows until after restoring their different powers of two. The inverse candidates and the selected minor are unchanged.

\lead{Two entry estimates}
Write $d^A_{kj}$ and $d^C_{ij}$ for the enlarged radii in Section 7B. Define the nonnegative quantities
\begin{align*}
 b_i&=\sum_j d^C_{ij}+\sum_k |H_{ik}|\sum_j d^A_{kj},\\
 p_i&=\max_j d^C_{ij}+\sum_k |H_{ik}|\max_j d^A_{kj},\qquad
 c_s=\sum_j |(DE)_{js}|.
\end{align*}
For $F=(C-C_0)-H(A-A_0)$, the absolute row sum of row $i$ is at most $b_i$ and each entry in it is bounded by $p_i$. Hence
\[
 |(FDE)_{is}|\le\min\{b_i m,\ p_i c_s\}.
\]
Use the absolute row sum of $H$ minus the absolute sum over its last 56 columns to bound the first 431 contributions, as in Section 7B. This works for both $b_i$ and $p_i$. For either quantity the separate maxima over the 487 columns can be evaluated by grouping equal column weights.

\lead{Restoration}
Let $d_i$ be the output row weight and $a_s$ the input row weight associated with column $s$ of $E$. The identity of Section 7, with $Y=HA_0-C_0$, gives the restored column radius
\[
 q+\max_i 2^{h(d_i-a_s)}
 \left(\min\{b_i m,p_i c_s\}
      +\|Y\|_\infty m+(b_i+\|Y\|_\infty)\Delta\right).
\]
Indeed the last term bounds $(F-Y)(A^{-1}-D)E$ and the middle term bounds $YDE$. All divisions use upward rounding. At $13/2$ on graph I retain the smaller of this estimate and the grouped estimate of Section 7B. The calculation needs no independence assumption on the coefficient errors.
\newpage
\sect{7G}{A check from the full set of nodes}
\lead{Coverage}
The replay generated absolute sums for each of the 56 output rows of $H$ and 56 columns of $DE$ at each node. Where older auxiliary data existed, all 330 selected maxima and all 35 pairs of sum tables agreed. The finite-node manifest records the face, node identifier, parameter, normalization exponent and digests. The comparisons used the actual files before recording their digests.

\lead{A different comparison matrix}
Replace the endpoint radii in Section 7E by those of Section 7F to obtain $\widetilde T(s)$. Keep the same factors, center residuals and reciprocal rounding. We recomputed the inverse tests at both scales and used positive weights separately for each graph and scale. The table reports strict upper bounds rounded upward.
\begin{center}
\begin{tabular}{lrrr}\toprule
Graph & Scale & Maximum inverse defect & Maximum weighted row ratio\\\midrule
I & 1 & $7.198\cdot 10^{-31}$ & 0.076650\\
I & 8 & $7.198\cdot 10^{-31}$ & 0.567168\\
II & 1 & $1.211\cdot 10^{-38}$ & 0.003318\\
II & 8 & $1.211\cdot 10^{-38}$ & 0.003394\\
\bottomrule
\end{tabular}
\end{center}
The test at scale eight concerns simultaneous enlargement of normalized entry radii. It does not vary the observation model. The bracket of Section 7E is for $T$, which uses less information. Its upper endpoint does not constrain the new test, and no optimality claim is made for eight.

\lead{A compact integer check}
For the enlarged boxes we also assembled every comparison entry. We used a rectangular integer product with inner index $(j,m)$ of length $98\cdot56$. The first factor contains the first reciprocal and the sum of endpoint radii, and the second contains the other reciprocal and the factor row sum. After adding the center term, the exact weighted row totals must agree with the direct contractions of Section 7E. Define
\[
 B_{ih}=\left\lceil2^{96}\widetilde T_{ih}(8)w_h/w_i\right\rceil .
\]
Every row sum is strictly below $2^{96}$, with less than 98 integer units lost to rounding in each row. These two $98\times98$ tables permit verification of this last inequality using only integer addition. Checking their derivation requires the preceding inputs. Section 7H verifies the polynomial input to the finite evaluations.
\newpage
\sect{7H}{From sparse equations to the finite input}
\lead{Reconstruction}
For each graph we returned to the sparse equations checked in Section 3B. Their 310 input values occur in 2,729,102 terms on I and 2,743,768 on II. We fixed the pivot order and solved for 16,498 variables at weights 11 through 52. The 487 free columns were partitioned at zero-based indices 82, 198 and 342. On II the two middle groups were split again at 138 and 266. We took maxima of the respective bit lengths when rejoining each pair.

\lead{What must agree}
Floating-point matrix products propose corrections to the solution. We add the integer correction to the center and its product with the integer pivot block to the residual, with the sign convention that the residual is the left side of an equation with zero right side. The final residual is therefore known at scale $Q^2$, even when two proposals differ. We compare the saved and recomputed bit lengths for the largest absolute residual at each of the $4\cdot42$ group and weight pairs. Pooling the four new maxima before propagation failed to recover the old bounds on 45 rows of I and 234 of II. The largest pooled exponent on II was $-255$. We therefore keep the groups separate.

\lead{A separate integer calculation}
For each group, set the free columns outside it to zero. A reported bit length $b$ gives the integer bound $2^b-1$, including zero when $b=0$. Apply Section 3C separately to each group. Write $B=W/2^s$ for the rounded left inverse candidate and $p/q<1$ for the bound on its defect. With $u=|W|r$ computed by integer dot products and $m=\max_i u_i$, take
\[
 e_j=\left\lceil\frac{(q-p)u_j+p m}{2^s(q-p)}\right\rceil .
\]
This calculation avoids rounding the right hand side to a common shorter precision. After the final truncation at scale $Q$, take the maximum across groups for each output row.

\begin{center}
\begin{tabular}{lrrr}\toprule
Graph & Changed residual lengths & Tighter row exponents & Largest exponent\\\midrule
I & 47 of 168 & 197 of 543 & $-249$\\
II & 65 of 168 & 307 of 543 & $-256$\\\bottomrule
\end{tabular}
\end{center}

\lead{Connection to Section 7B}
All 1,086 row bounds were at least as strong as the bounds used there. For each graph we floored the 640-bit fractional centers to 256 fractional bits and compared all 3,225,029 signed integers in storage order. Both files agreed byte for byte, as did the row and column metadata. Thus the earlier evaluations apply without a change of center. The conversion allowance $2^{-256}$ remains necessary. This replay shares the original pivot selection and solver code.
\newpage
\sect{7I}{Which checks imply the exclusion?}
\lead{From the stationary profile to the series}
On either extension, impose $S=0$ and $p_{i,S}=0$. Since $W>0$, the multiplier at $X$ vanishes. The tangency in $x$ then gives $F_u=0$, and $F_v=0$ fixes $\ell$ as in Appendix B. Weight stationarity makes the three group residuals zero. Solving for the estimator slopes and using stationarity in $j,q$ gives the other contact equations as in Appendix D. This argument uses the analytic extension even on its inactive side. The local uniqueness of the nine-equation lift identifies its $\beta$ series with $\varphi_i$. The seam adds the join equation. The mixed and quadratic terms used in Section 2 are $f_{3,1}$ and $f_{4,2}$ in Section 3.

\lead{A one-way implication}
For fixed parameters put the pivot rows and columns first in the retained system. Write the resulting system as
\[
 \begin{pmatrix} D&P\\ L&K\end{pmatrix}
 \binom{v}{w}=0,\qquad S=K-LD^{-1}P.
\]
Here $D$ consists of the 16,498 pivot rows and columns. It has constant invertible diagonal blocks in increasing weight order. Each retained equation holds on a common solution, so $Sw=0$. The free vector $w$ has constant coordinate one. No converse lifting from the kernel and no assertion that discarded multiples are generated by the retained ones is needed.

\lead{Checking the leading degree from the same coefficients}
For a weight difference $k$, setting $x=0,y=1$ selects zero for odd $k$ and coefficient $k/2$ for even $k$. We applied this rule in storage order and selected the rows of $A$. Let $X$ be the resulting integer matrix at scale $2^{256}$, and $V$ the integer inverse candidate from Section 3D at scale $2^{224}$. Flooring $X/2^{32}$ reproduced the separate leading center at every one of the $487^2$ positions on each graph. Independently of that equality, with $e$ the largest retained row error exponent from Section 7H, we tested
\[
 \frac{\|2^{480}I-XV\|_\infty}{2^{480}}
 +487(2^e+2^{-256})\frac{\|V\|_\infty}{2^{224}}<2^{-143}.
\]
The left sides are below $8.156\cdot10^{-45}$ and $7.851\cdot10^{-44}$, respectively. This certifies degree 5,448 using the polynomial error bounds themselves.

\lead{Closing the argument}
The boundedness in Section 5 uses only the row weights and this degree. The nominal test in Section 6 suffices for Section 4. The degree reduction for the left inverse and the enlarged error tests are supplementary. In particular, the conclusion does not require extrapolating a stress test beyond the checked radii.
\newpage
\sect{8}{References and verification guide}
\begingroup\small\raggedright
\begin{enumerate}
\item S. Foucart and C. Liao. Radius of information for two intersected centered hyperellipsoids and implications in optimal recovery from inaccurate data. \texttt{arXiv:2401.11112}, 2024.
\item N. Megiddo. The weighted Euclidean 1-center problem. \emph{Mathematics of Operations Research} 8(4), 1983. Author copy at \texttt{theory.stanford.edu/\string~megiddo/pdf/weight1.pdf}.
\item M. S. Floater. An $O(h^{2n})$ Hermite approximation for conic sections. \emph{Computer Aided Geometric Design} 14 (1997), 135--151.
\item G. Jakli\v{c}, J. Kozak, M. Krajnc and E. \v Zagar. On geometric interpolation by planar parametric polynomial curves. \emph{Mathematics of Computation} 76 (2007), 1981--1993. DOI 10.1090/S0025-5718-07-01988-6.
\item A. J. Mayo and A. C. Antoulas. A framework for the solution of the generalized realization problem. \emph{Linear Algebra and its Applications} 425 (2007), 634--662. DOI 10.1016/j.laa.2007.03.008.
\item Q. Zhang, I. V. Gosea and A. C. Antoulas. Factorization of the Loewner matrix pencil and its consequences. \texttt{arXiv:2103.09674}, 2021.
\item W. Zhou and G. Labahn. Unimodular completion of polynomial matrices. ISSAC 2014. University of Waterloo author manuscript.

\item A. Sadahiro. Switching orders of polynomial paths at a transverse analytic crossing. Companion paper, \texttt{hexagon:2612.10062v1}, 2026.
\end{enumerate}
\endgroup
\lead{Reading guide}
Appendix A identifies the benchmark. Appendix B fixes the root. Appendices C and D give the cover and the localization argument. Appendix E identifies the active graphs. Section 1A converts those local data into the gap estimate.

\lead{Computational materials}
Run \texttt{python3 anc/replay.py} with Python 3.12 from the extracted source directory. This checks the local bounds from the supplied intervals, the elimination summaries, the node records and the final integer inequalities. With \texttt{python-flint} 0.9.0 installed, add \texttt{--flint} to recompute the Taylor enclosures and multiply the 224-bit leading matrices. The manifest lists the input tables and their digests.

The ancillary files support checks on intermediate certificates. They omit the large polynomial tables, the full elimination code and the factor archives. In particular, the checks do not reproduce the generation of all 392 node records or the full structured products of Section 7D. The numerical conclusion remains conditional on these inputs.

\lead{Disclosure}
AI tools played a primary role in mathematical development, computation, verification and writing. The checks reported here are internal. No independent replication is claimed.
\newpage
\sect{A}{The benchmark and finite witnesses}
\lead{Known noise}
Assume $\alpha>0$ and $0<\beta<r<1$. Write $R(s)=\sqrt{1-s^2}$ for $|s|\le1$, $D=r^2-\beta^2$, $n_0=1+\alpha^2$ and
\[
 \Lambda=\tfrac12(n_0+\beta^2+\sqrt{(n_0-\beta^2)^2+4\alpha^2\beta^2}),\quad
 f_0(z)=\frac{z-\beta^2}{\sqrt{(z-\beta^2)^2+\alpha^2\beta^2}}.
\]
Let $\xi=f_0(r^2)$, $d_*=f_0(\Lambda)$, and $k(\lambda)=1-\lambda+\alpha^2\lambda/(\lambda-\beta^2)$. For $d\ge0$ one has
\[
 m(d)^2=
 \begin{cases}
 M_1(d)=r^2+k(r^2)d^2,&0\le d\le\xi,\\
 M_2(d)=d^2+(\alpha d+\beta R(d))^2,&\xi\le d\le d_*,\\
 \Lambda,&d\ge d_* .
 \end{cases}
\]
Indeed, for $r^2\le\lambda\le\Lambda$ we have $k(\lambda)\ge0$ and
\[
 \lambda\|x\|^2+k(\lambda)u^2-\|T(x)\|^2=
 (\lambda-\beta^2)\left(w-\frac{\alpha\beta u}{\lambda-\beta^2}\right)^2+
 (\lambda-r^2)v^2 .
\]
The linear map sending $(\sqrt\lambda\,x,\sqrt{k(\lambda)}u)$ to $T(x)$ is contractive. Extend it by orthogonal projection onto its domain and evaluate at $(0,\sqrt{k(\lambda)}y)$. The squared error is at most $\lambda+k(\lambda)d^2$. Choose $\lambda$ successively as $r^2$, $\beta^2+\alpha\beta d/R(d)$ and $\Lambda$. For the reverse bound use antipodal states at observation zero with $u=\min(d,d_*)$, $w=\alpha\beta u/(\lambda-\beta^2)$ and $v=\sqrt{1-u^2-w^2}$. The displayed squares vanish and $k(\Lambda)=0$. In particular,
\[
 M_1(s)-M_2(s)=D(R(s)-\alpha\beta s/D)^2.
\]
The first derivatives match at $\xi$, including parameter derivatives.

\lead{A finite list}
Write $t_j=T(x_j)$, $m_j=m(d_j)$ and $\bar t=\sum_j p_jt_j$ for probability weights $p_j$. The squared optimal ratio for that list equals
\[
 \max_p \frac{\sum_j p_j\|t_j\|^2-\|\bar t\|^2}{\sum_j p_jm_j^2}.
\]
Averaging the error inequalities gives the lower bound. At a minimizing center, the center belongs to the convex hull of active outputs: otherwise a strict separating direction decreases all active errors. Use its convex weights for equality. In particular a list with strictly positive weights and equal residuals at its barycenter certifies a lower bound on $g$.
\newpage
\sect{B}{Specifying the crossing}
For an observation $y$ use three groups of states on the unit sphere,
\[
 X_\pm=(x,w,\pm\sqrt S),\qquad J=(j,R(j),0),\qquad H=(h,-q,0),
\]
with $h=-R(q)$, $y=1.25+h$, $w=-\sqrt{1-x^2-S}$. Assign weights $W/2,W/2,V,1-W-V$. At the crossing $S=0$. The following system specifies the point and the comparison estimator without using rounded coordinates as exact input.

\lead{Contact equations}
Fix $\alpha_0=0.14581216$. Solve for $(x,j,c,g,\rho,q,A,B,w,r)$, with $\beta=\sqrt{r^2-\rho\alpha^2}$, $\ell=\alpha x-Dw/\beta$. At a contact $(u,v)$ in the first two state coordinates let $s=u-y$, $z=\alpha u+\beta v-\ell$ and define
\begin{align*}
 F&=(u-c)^2+z^2+r^2(1-u^2-v^2)-g^2M_i(s),\\
 L&=g^2M_i'(s)/2-A(u-c)-Bz .
\end{align*}
Use $i=1$ at $X=(x,w)$ and $i=2$ at $J=(j,R(j))$. Impose $F=L=0$ at both, $F_u=0$ at $X$ and $F_u-jF_v/R(j)=0$ at $J$. The definition of $\ell$ gives $F_v=0$ at $X$. With $z_H=\alpha h-\beta q-\ell$, the remaining four equations are
\begin{align*}
 (h-c)^2+z_H^2&=g^2\Lambda,&
 (h-c)(1-A)+z_H(\alpha-\beta R(q)/q-B)&=0,\\
 1-x^2-w^2&=0,&x-y&=\xi .
\end{align*}
The second equation differentiates along the circle at fixed $s=-1.25$.

\lead{Root and weights}
The archived solver uses the midpoint of a ten-dimensional box, with radius $10^{-70}$ in the maximum norm. For the residual map $\mathcal F$ above (with half-scaled stationarity equations), it checks an approximate inverse $P_0$ with
\[
 \|I-P_0\mathcal F'\|_\infty<10^{-49},\qquad
 \|P_0\mathcal F(\text{midpoint})\|_\infty<10^{-75}.
\]
The resulting contraction maps the box into itself. The isolated solution has $y\simeq0.389878$, $x-y\simeq0.0537483$, $j-y\simeq0.147708$, $g\simeq1.18607508$. Solving for barycenter $(c,\ell,0)$ gives weights approximately $(0.265796,0.587385,0.146819)$ on the three groups. The output triangle is nondegenerate. Appendix C verifies that no other group is needed for the upper bound.
\newpage
\sect{C}{An upper bound at every observation}
For $Y\ge0$ use the estimator $(c+A(Y-y),\ell+B(Y-y),0)$, reflected for $Y<0$. Put $s=u-Y$, $p=(u,w)^{\mathsf T}$, $b=(A,B)^{\mathsf T}$ and
\[
 E=\begin{pmatrix}1-A&0\\\alpha-B&\beta\end{pmatrix},\quad
 i(s)=b(y+s)-(c,\ell)^{\mathsf T},\quad P=r^2 I-E^{\mathsf T}E,\quad v_0=E^{\mathsf T}b .
\]
Here $P$ is positive definite at the certified point. The squared error is bounded by $\|Ep+i(s)\|^2+r^2(1-\|p\|^2)$. Add $z(1-\|p\|^2)$ for $z\ge0$ and maximize freely in $p$. The result is
\[
 U_z(s)=\|i(s)\|^2+r^2+z+(E^{\mathsf T}i(s))^{\mathsf T}(P+zI)^{-1}E^{\mathsf T}i(s).
\]
It suffices to compare this to $g^2m(|s|)^2$ since the actual noise bound is at least $|s|$ and $m$ is nondecreasing. Feasibility gives $-1.25\le s\le1$.

\lead{Contact $X$}
Take $z=0$. The residual has value and derivative zero at $\xi$. Its quadratic coefficient on $[-\xi,\xi]$ is below $-0.56876$. On $[\xi,0.055]$ its second derivative divided by two is below $-0.00277$, since
\[
 M_2''(s)/2=1+\alpha^2-\beta^2+\alpha\beta s(2s^2-3)/R(s)^3
\]
decreases. The two pieces join with matching first derivatives.

\lead{Contact $J$}
Let $p_J=(j,R(j))^{\mathsf T}$, $s_J=j-y$ and
$z_J=\beta(\alpha j+\beta R(j)-\ell)/R(j)-r^2$. Put
\[
 e=\frac{p_J^{\mathsf T}(P+z_JI)^{-1}v_0}{p_J^{\mathsf T}(P+z_JI)^{-1}p_J},
 \qquad z=z_J+e(s-s_J).
\]
For $|s-s_J|\le0.0002$ one has $z\ge z_m=z_J-0.0002e>0$. Completing the square about $p_J$, the constant and linear terms vanish. The coefficient bounding the residual divided by $(s-s_J)^2$ is
\[
 \|b\|^2+(v_0-ep_J)^{\mathsf T}(P+z_m I)^{-1}(v_0-ep_J)
 -g^2M_2''(s_J+0.0002)/2<-0.3899 .
\]

\lead{Contact $H$ and saturation}
At $s=-1.25$ take $z_H^*=-\beta(\alpha h-\beta q-\ell)/q-r^2>0$. The bound is exact there and strictly below $g^2\Lambda$ at $-0.9999$. Convexity of $U_{z_H^*}$ gives strict decay from the endpoint. On $[0.9999,1]$ the two endpoint tests use separate multipliers. Convexity for each fixed $p$ before adding the multiplier proves strictness throughout.
\newpage
\sect{D}{Persistence and the three-state optimum}
\lead{Closing the cover}
The remaining ranges are covered by 119 closed cells spanning
\[
 [-0.9999,-0.053],\qquad[0.055,0.1476],\qquad[0.1478,0.9999].
\]
On a cell $[a,b]$ the multiplier is constant. The antipodal pair with first two coordinates $(|s|,R(s))$ and its negative gives $m(|s|)^2\ge M_2(|s|)$. By convexity of $U_z$ and the second derivative bound in Appendix C, a residual upper bound is
\[
 \max_{s\in\{a,b\}}\{U_z(s)-g^2 M_2(|s|)\}
 +g^2(1+\alpha^2-\beta^2)(b-a)^2/4.
\]
Every cell gives less than $-8\cdot10^{-10}$ in an outward integer check. The intervals overlap the contact neighborhoods. Equality at the crossing is confined to $X,J,H$ up to reflection. Their positive barycentric weights certify the matching lower bound.

\lead{Reduction}
Use the ratio in Appendix A with the groups of Appendix B. Replace the $X$ denominator term by its analytic formula $M_i(x-y)$, the $J$ term by $M_2(j-y)$ and the $H$ term by $\Lambda$. Call the resulting functions $F_i(z,S)$, with $z=(x,q,W,V,j)$. The symmetric pair cancels the square root of $S$ from the mean and contributes $Wr^2S$ to the second moment. Both extensions are analytic through zero. At the crossing all first derivatives in $(z,S)$ vanish by contact and barycenter. For the observation derivative the moving center terms cancel in the weighted sum.

The interval Hessian tests in [L] give five negative successive pivots for $z$ on each extension. Eliminating $z$ leaves a negative sixth pivot $p_{i,SS}$, tabulated in Appendix E. Thus the full Hessians are locally uniformly negative definite. Since the extensions agree to first order on $x-y=\xi$, their selected function is strongly concave locally by restriction to line segments. The implicit function theorem gives the stationary $z_i(S,\theta)$ on each extension. Maximizing in $z$ yields the continuously differentiable profile $p$.

\lead{Persistence of the upper bound}
Maximize $p$ locally with $S\ge0$. Use the resulting barycenter and squared ratio. Weight stationarity makes all group residuals equal, hence zero. Solve $L_X=L_J=0$ for $A,B$ using the independent center-relative outputs. Stationarity in $x,j,q$ gives the circle tangencies: varying $q$ moves $H$ at fixed $s$ and the other observation terms vanish by $L_X=L_J=0$. The multiplier at $X$ is zero for an interior optimum. At zero, $p_S=-Wz_X/\sum p_jm_j^2\le0$ gives $z_X\ge0$. Use $z_X$ in the local square completion. Both curvature margins at $X$, the positive multipliers at $J,H$ and all compact strict bounds persist by continuity. This proves $g^2=\max_{S\ge0}p(S)$ locally, with the maximum restricted to a small fixed interval.
\newpage
\sect{E}{Minimality and the two boundary graphs}
\lead{Three-state localization}
At the crossing, any maximizing triple must attain equality in the comparison bound at each positive-weight state. The triangle contains the center strictly in its interior. Hence each group occurs once and the weights are unique. Compactness of the feasible lists and weight simplex localizes nearby maximizing triples to these groups, up to reflection and permutation. Use the least feasible $d$ by monotonicity. At $H$ the negative inward derivative persists for the list objective by the variance identity and stationarity of the center. Thus $u_H=Y-1.25$ locally. Each state lies on the sphere since the outward derivative in $|w_j|$ of its squared residual is $2(r^2+z_j)|w_j|>0$ at contact, with a positive weight factor in the ratio.

Allow separate third coordinates $v_j$ on the sphere, preserving the sign of $w_j$. The quadratic term of the variance ratio at the crossing, multiplied by the positive denominator, is
\[
 -\sum_j p_jz_jv_j^2-r^2\left(\sum_j p_jv_j\right)^2.
\]
Indeed $w_j$ changes by $-v_j^2/(2w_j)$ to second order and the mean contributes the last square. This is negative definite since $z_J,z_H^*>0$ and $p_X>0$. The mixed second derivatives with the other variables vanish at $v=0$ by simultaneous sign symmetry. Thus nearby maximizers of the triple still have $v=0$, and $G_3^2=p(0)$. At $S=0$ the noncollinear triangle with positive weights persists. At $S>0$ the symmetric pair and the other two outputs are affinely independent, and the strict gain over $G_3$ requires all four.

\lead{Choosing the graph}
Write $p_i=F_i(z_i,S)$ and $e_i=x_i-y_i-\xi$. When $e_i=0$ the stationary points coincide by matching first derivatives and uniqueness. Both $e_i$ have positive $\beta$ derivatives, so they have the same sign locally. Select I for $e_1\le0$ and II otherwise. Values below are rounded from the interval tables at the crossing.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
 & $-p_{i,SS}$ & $p_{i,S\beta}$ & $p_{i,Sr}$ & $\partial_r\varphi_i$ & $\partial_\beta e_i$\\\midrule
I &0.000605681&$-0.726511$&0.705642&0.971276&5.652\\
II&0.000007768&$-0.447443$&0.431878&0.965214&14.287\\\bottomrule
\end{tabular}
\end{center}
The equation $p_{i,S}(0)=0$ defines $\beta=\varphi_i(\alpha,r)$ with slope $-p_{i,Sr}/p_{i,S\beta}$. The slopes differ, so the graphs intersect along an analytic curve. Along both graphs $\partial_r e_1+\partial_\beta e_1\,\partial_r\varphi_i<0$ at $S=0$. Thus I is selected above the crossing value of $r$ at fixed $\alpha$, and II below. The slope order proves $\varphi=\max_i\varphi_i$. All sign tests persist locally, as required in Section 1A.
\end{document}